\documentclass[11pt,a4paper]{article}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=25mm,headheight=14pt,headsep=7mm]{geometry}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.89]{helvet}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype,xcolor,fancyhdr}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{182F42}
\definecolor{accent}{HTML}{09685F}
\hypersetup{linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Five copies suffice for exact magic state concentration in dimension five},
 pdfsubject={The copy threshold, all one-site success effects and a two-site counterexample},
 pdfauthor={Mack Grenfell}}
\newtheoremstyle{result}{.65em}{.65em}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\F}{\mathbb F_5}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Fstab}{F_{\mathrm{stab}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\thispagestyle{plain}
\begingroup
\setlength{\parindent}{0pt}
\renewcommand{\sfdefault}{lmss}
{\fontsize{23}{27}\selectfont\bfseries\color[HTML]{182B36} Five copies suffice for exact magic state\\ concentration in dimension five\par}
\vspace{5pt}
{\color[HTML]{05665E}\large The one-site optimum and a two-site counterexample\par}
\vspace{6pt}
{\sffamily\color[HTML]{182B36}Mack Grenfell\hfill{\color[HTML]{42616C}\small 16 December 2026}\par}
\endgroup\vspace{10pt}
\noindent
\begingroup\small\color[HTML]{182B36}\textbf{Abstract.}
For an unknown pure state on one five-level site, we classify the
success probabilities of exact five-copy stabilizer protocols.
A reachable fixed pure nonstabilizer target must be a cubic phase state
up to Clifford encoding. For such targets, all probabilities arise by
choosing how often to retain each of 120 outcomes of one circuit.
Keeping them all is optimal at every input, with peak $3/4$ and Haar
mean $40/63$. On two sites an adaptive ordering can beat this decoder.
On arbitrary blocks its probability lies between $9/20$ and $4$ times
the stabilizer infidelity. With four copies, exactness on a set of
positive Haar measure forces zero success for any fixed target outside
the stabilizer polytope.\par\endgroup

\section{Results}
Put $K=\F$, $\omega=e^{2\pi i/5}$, $V=K^n$ and $D=5^n$. Each copy is a unit
vector $\psi\in\C^V$ on $n\ge1$ five-level sites (ququints), with arbitrary
entanglement. Write
\[
 M_5=5^{-1/2}\sum_{t\in K}\omega^{t^3}\ket{t},\qquad
 F=\Fstab(\psi)=\max_{g\ {\rm stabilizer}}|\langle g,\psi\rangle|^2,
\]
where $g$ ranges over unit stabilizers of the whole block. An instrument
may prepare stabilizer ancillas or mixtures thereof, apply Cliffords,
measure Paulis resolving individual eigenvalues, discard registers and
use classical randomness and feedforward. Success must be flagged in
finite time, with no uniform depth bound.

The instrument and target are fixed independently of $\psi$.
Unless a promise is specified, \emph{exactness} is required on every
pure power $\psi^{\otimes k}$. Whenever success has positive probability,
the corrected output conditioned on success, averaged over all records
and randomness, must equal the target.

\begin{theorem}[Uniform concentration]\label{thm:five}
For every $n$ one such instrument on $\psi^{\otimes5}$ returns $M_5$
exactly on success. Its probability satisfies
\begin{equation}\label{eq:bounds}
 \frac9{20}(1-F)\ \le\ P(\psi)\ \le\ \min\{1-F^5,\,4(1-F)\}.
\end{equation}
The slope $4$ and the coefficient bounds in \eqref{eq:second} are sharp.
The circuit uses $O(n)$ one- and two-site Clifford gates and $O(n)$
single-site readouts.
\end{theorem}

\begin{theorem}[Copy threshold]\label{thm:lower}
Fix $n$ and a pure nonstabilizer target on any finite number of sites.
With at most four copies, exactness on a set of pure inputs of positive
Haar measure forces the success map to be zero. This also holds for
fixed mixed targets outside the stabilizer polytope
(Proposition~\ref{prop:mixed}).
\end{theorem}

\begin{theorem}[One site]\label{thm:opt}
For $n=1$, an exact five-copy instrument for a pure nonstabilizer
on $m\ge1$ sites can succeed on a pure power only if the target is
Clifford-equivalent to $M_5\otimes\ket0^{\otimes(m-1)}$. For each such
target the success effects compressed to the symmetric space form the
$120$-dimensional box \eqref{eq:box}. Its largest element gives $P(\psi)$
at every input and uniquely maximizes Haar mean success.
\end{theorem}

\begin{theorem}[Two sites and beyond]\label{thm:adapt}
For each $n\ge2$ another exact five-copy instrument for $M_5$ succeeds
on every pure nonstabilizer and strictly exceeds $P$ on some inputs.
\end{theorem}

\newpage
\topic{What is special about dimension five}
The companion \cite{prime} extracts a prescribed cubic phase state
from $p$ copies for every prime $p\ge5$. At $p=5$ it rules out four
copies for every one-site target with amplitudes $5^{-1/2}\omega^{f(t)}$
where $f$ has degree three or four, and for its Clifford images.
Here the four-copy obstruction covers \emph{any} pure nonstabilizer
target on any finite number of sites.
We determine the entire set of one-site success probabilities and
show where the pointwise optimality of our decoder breaks down.

A success effect is the positive operator whose expectation gives the
success probability. Its compression to the symmetric space determines
that probability on every pure power. Theorem~\ref{thm:opt} holds even
for instruments whose success and failure maps are each completely
stabilizer-preserving (Section~\ref{sec:branches}). The threshold and
target restriction need this condition only on success. For the box,
positivity alone on the complementary effect is insufficient
(Section~\ref{sec:effects}).

For each $n$ the pure nonstabilizer targets reachable with five copies and
positive probability on \emph{all} pure nonstabilizers are exactly
the padded cubic states up to Clifford equivalence. Indeed, pad an
unknown single site with $n-1$ zero sites and apply Theorem~\ref{thm:opt}.
Conversely, use Theorem~\ref{thm:five} and a Clifford encoding.
The padding argument also proves pointwise optimality of $P$ on
every Clifford encoding of a single unknown site with fixed pure stabilizer
ancillas. The score law is Clifford invariant and tensoring with
a stabilizer leaves $P$ unchanged by \eqref{eq:shear}. Theorem~\ref{thm:adapt}
shows why this argument cannot settle the full block problem.

\topic{Related work}
Rizzo and Leone introduced universal exact concentration. They find the
six-copy threshold and the optimal six-copy probability for a pure qubit
and a CCZ target, and ask about qudits
\cite[Thms.~1, 5 and 12, pp.~3, 13 and 21, Discussion, p.~5]{rl}.
Clarke obtains the six-copy qutrit threshold for a Norrell target,
a sharp Haar yield and a classification of single-qutrit targets
\cite[Thms.~1, 2 and 6, pp.~2, 6 and 14]{clarke}.
We use his branch and Pauli-check arguments. For six qutrits and a
Norrell target there is no single pointwise optimum
\cite[Cor.~2, p.~2, and Sect.~6]{hesse}. In dimension five a
classification of two relative checks and a phase-space bound on their
weights give the full set of attainable success effects on the symmetric space.

For eight copies of one qubit, Zhang attains CCZ success $m_3$
\cite[Thm.~1]{zhang}, where $m_3=(1-x^6-y^6-z^6)/2$ in Bloch coordinates.
Butler reports a matching operational bound and a larger optimum
$7m_3/6$ for completely stabilizer-preserving instruments
\cite[Thms.~1--2]{butler}. For entangled qubit blocks an eight-copy
CCZ protocol has a dimension-independent bound and an asymptotic
converse \cite[Thms.~1--2, pp.~1--2]{eight}.

The target $M_5$ itself is the
familiar cubic Alltop vector \cite[Eqs.~(9), (14), pp.~6, 8]{alltop}.
Four-site Reed--Muller distillation in dimension five
\cite[Def.~6, p.~8]{cab} improves inputs near a prescribed resource.
In our task even inputs with unknown amplitudes must give the same
\emph{exact} output on success. The proofs below use no stabilizer-rank
assumption.

\topic{Relation to the prime-dimensional construction}
At $p=5$ our decoder pools the four nonzero outcomes of the success
test in \cite[Sect.~2]{prime}. For a prescribed coefficient
$\kappa\in K^\times$ we compare effects on arbitrary inputs.
The basis permutations below are instances
of the stochastic orthogonal action of \cite[Lems.~4.5 and 4.13]{gnw}. Let $N$ differentiate the degree-at-most-four
interpolant of the five copy coordinates. The cardinal polynomials
$1-(X-j)^4$ give $(N^3)_{ij}=-24(i-j)=i-j$ and $(N^3)^2=0$.
At this prime the Cayley transform is
$G_\lambda=(I+\lambda N^3/2)(I-\lambda N^3/2)^{-1}=I+\lambda N^3$.
With $U_G\ket{x}=\ket{Gx}$ the companion's fixed-outcome effect becomes
\[
 E_\kappa=\tfrac15\sum_{\lambda\in K}
            \omega^{\lambda(6\kappa)/2}U_{G_\lambda}.
\]
In the Newton coordinates of Section~\ref{sec:decoder}, $G_\lambda$
adds $\lambda(r+c),\lambda c$ to $u,v$. The positive Fourier gate
before readout has matrix entries $D^{-1}\omega^{a\cdot u+b\cdot v}$.
Hence the input ket for $(a,b)$ has the negative exponent.
Translating it gives eigenvalue $\omega^{+\lambda h}$ with
$h=a\cdot(r+c)+b\cdot c$. Thus $E_\kappa$ selects $h=-3\kappa$,
giving cubic coefficient $-2h=\kappa$ on identical copies.
For every $c$ the score is constant on each measured line,
$S=0$ implies $h=0$, and there is no further rejection.
Thus on arbitrary inputs our success effect is
$\sum_{\kappa\ne0}E_\kappa=I-\tfrac15\sum_\lambda U_{G_\lambda}$.
For identical copies each $E_\kappa$ with $\kappa\ne0$ has probability
$P/4$ by \eqref{eq:moment}. Thus any prescribed nonzero outcome alone has probability at least
$9(1-F)/80$. This comparison identifies the acceptance projectors.
It makes no assertion about equality of the corrected output channels.

\topic{Weyl conventions}
For $u=(u_q,u_p),v\in E=V\oplus V$ put
\[
 [u,v]=u_p\cdot v_q-v_p\cdot u_q,\qquad
 W(u)\ket{x}=\omega^{u_p\cdot(x+u_q/2)}\ket{x+u_q}.
\]
Here $1/2=3$ in $K$. Multiplication gives
$W(u)W(v)=\omega^{[u,v]/2}W(u+v)$. Paulis are Weyls up to fifth-root
phases. Cliffords normalize this group. Measurement of a Pauli resolves
its individual eigenvalues. For an isotropic label subspace $L$
and $\lambda\in L^*$ the joint eigenspace with eigenvalues
$\omega^{\lambda(u)}$ has projector
\begin{equation}\label{eq:code}
 P_{L,\lambda}=5^{-\dim L}\sum_{u\in L}\omega^{-\lambda(u)}W(u),
 \qquad \rank P_{L,\lambda}=5^{n-\dim L}.
\end{equation}
Indeed the Weyls restrict to a representation of $L$ and only $W(0)$
has nonzero trace. For $\dim L=n$, so $L=L^\perp$, these eigenlines
are the stabilizer rays. There are finitely many. On one site
a nonzero momentum cannot fix a full-support ray. A translation by
$q\ne0$ fixing $M_5$ up to a Pauli phase would make $(x+q)^3-x^3$
affine in $x$, impossible since $3q\ne0$. Thus $M_5$ is a nonstabilizer.

Affine basis permutations, Fourier transforms and phases of degree at most
two are Clifford by conjugating shifts and characters. In particular any
nonzero Weyl label can be taken to a single-site momentum. If its shift
is nonzero, a linear change moves it to the first coordinate and a
quadratic phase cancels its momentum, after which Fourier interchanges the
two. For commuting independent labels clear the first momentum from the
remaining generators and repeat on the other sites. Translations adjust
the eigenvalues. This decodes any space in \eqref{eq:code} into fixed
computational digits and free digits. A commuting Pauli acts on the free
digits as a Pauli, scalar exactly when its label belongs to $L$.

\section{A coherent coordinate on a line}\label{sec:decoder}

Index the copies by $i=0,\ldots,4$. We identify an affine line and
keep its coordinate coherent. Cycling the copies advances that coordinate
by one. A Pauli readout makes each step contribute a quadratic phase,
whose discrete integral is cubic.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Operation & New classical data & Coherent registers\\
\midrule
Change basis and read two words & $c,a$ & $r,b,z$\\
Measure the line and choose an origin & $r_0,b_0$ & $y,z$\\
Change $z$ to $w$ and read a Pauli & $j$ & $y,w$\\
Correct the phase and discard $w$ & --- & $t$ in state $M_5$\\
\bottomrule
\end{tabular*}
\end{center}

\topic{Change of basis}
Replace the five computational words $x_i\in V$ by their Newton coefficients,
\[
 x_i=u+i v+\binom{i}{2}z+\binom{i}{3}r+\binom{i}{4}c.
\]
This is invertible by triangularity. Write
$\Phi(u,v,z,r,c)=\prod_i\psi(x_i)$. Pascal's identity, including
$\binom5j=0$ in $K$ for $1\le j\le4$, gives
\[
 \Phi(u+v,v+z,z+r,r+c,c)=\Phi(u,v,z,r,c).
\]
Apply positive Fourier transforms to $u,v$. The amplitude is
$D^{-1}f(c,r,z,a,b)$, where
\[
 f(c,r,z,a,b)=\sum_{u,v\in V}\omega^{a\cdot u+b\cdot v}\Phi(u,v,z,r,c).
\]
Substitution of $u+v,v+z$ on the left gives the cycle identity
\begin{equation}\label{eq:cycle}
 f(c,r+c,z+r,a,b-a)=\omega^{(b-a)\cdot z} f(c,r,z,a,b).
\end{equation}

\topic{Line measurement}
Measure $c,a$ and reject if $S=(c,-a)=0$. Otherwise express $(r,b)$
in a basis starting with $S$. Measure all but the first digit. The
remaining digit $y\in K$ is coherent on the line
\[
 (r,b)=(r_0,b_0)+y(c,-a).
\]
For the normalization used below, choose an origin uniformly on that line.
Starting with the origin from the measured digits, measure a fresh uniform
ququint $e$, move the origin by $eS$ and translate the retained digit by
$-e$. Accept precisely when
\begin{equation}\label{eq:score}
 h=a\cdot r_0+a\cdot c+b_0\cdot c\ne0 .
\end{equation}
The same score results from using $(r,b)$ because the terms in $y$
cancel. In particular the decision uses only classical data. Every
subsequent outcome is retained.

\topic{The Pauli readout}
Set $w=z-y r_0$ and apply the phase with exponent $-y(b_0-a)\cdot w$.
Suppressing common factors, write the work vector at $y$ as
\[
 g_y(w)=\omega^{-y(b_0-a)\cdot w}
 f(c,r_0+yc,w+y r_0,a,b_0-ya).
\]
With $\ell=(b_0-a)\cdot(r_0-c)$ the cycle becomes
\begin{equation}\label{eq:recurrence}
 g_{y+1}=\omega^{-hy^2+\ell y}W(S)^y g_y .
\end{equation}
Indeed \eqref{eq:cycle} moves $w$ to $w+yc$. The exponent changes by
\begin{align*}
 &(b_0-a-ya)\cdot(w+y r_0)
 -(y+1)(b_0-a)\cdot(w+yc)+y(b_0-a)\cdot w\\
 &\hspace{8em}=-hy^2+\ell y-ya\cdot w-3y^2 a\cdot c .
\end{align*}
The last two terms give exactly the Weyl phase on $\ket w$.

Measure $W(S)$ with eigenvalue $\omega^j$. Its projector is
$\Pi_j=5^{-1}\sum_{s\in K}\omega^{js}W(S)^{-s}$. Use a uniform
control $s$, apply the controlled Weyl $W(S)^{-s}$, then Fourier
transform the control with positive sign and read $j$. The controlled
action is Clifford since it sends $w$ to $w-sc$ with phase exponent
$s a\cdot w-3s^2 a\cdot c$. In output coordinates this gives
\begin{equation}\label{eq:projection}
 B_{j,y}(w):=5(\Pi_jg_y)(w)
   =\sum_s\omega^{js+s a\cdot w+3s^2a\cdot c}g_y(w+sc).
\end{equation}
Since $\Pi_jW(S)^y=\omega^{jy}\Pi_j$, setting $m=\ell+j$ yields
\[
 B_{j,y+1}=\omega^{-hy^2+m y}B_{j,y}.
\]
This vector identity holds on degenerate eigenspaces and on zero branches.

\topic{Correction}
The polynomial
\[
 R(y)=d y^3+Q(y),\qquad d=-2h,\qquad
 Q(y)=(3h+3m)y^2-(h+3m)y
\]
satisfies $R(0)=0$ and $R(y+1)-R(y)=-hy^2+m y$ in $K$.
Thus $B_{j,y}=\omega^{R(y)}B_{j,0}$. Remove $Q$ by a diagonal
Clifford and relabel $\ket y\mapsto\ket{d^{-1}y}$.
On success $d^4=1$, so the amplitude at output $t$ and work word $w$ on this record is
\begin{equation}\label{eq:amplitude}
 \frac{\omega^{-Q(dt)}B_{j,dt}(w)}{5\sqrt5 D}
   =\frac{\omega^{t^3}B_{j,0}(w)}{5\sqrt5 D}.
\end{equation}
The factors $D^{-1},5^{-1/2},5^{-1}$ come respectively from the two
block Fourier transforms, the random origin and the Pauli projector.
A nonzero record therefore splits off exactly $M_5$, even before the
work register is discarded.

Every operation takes linearly many elementary gates or fewer. The
Newton transform acts separately at each site. For the line measurement
use a nonzero pivot of $S$, rescale that digit and subtract its multiples
from the others. The work translations, bilinear phases and controlled
Weyl each require only a constant number of gates per site. A fixed
origin would save one ancillary readout.

\topic{The probability}
Since the event depends only on the measured line and $c,a$,
\begin{equation}\label{eq:mass}
 P(\psi)=D^{-2}\sum_{c,r,z,a,b:\ a\cdot r+a\cdot c+b\cdot c\ne0}
             |f(c,r,z,a,b)|^2.
\end{equation}
The full readout here is a device for computing a probability. Performing
it in the circuit would destroy coherence. To check \eqref{eq:mass}
directly from \eqref{eq:amplitude}, sum over $t$ by the substitution
$y=dt$, then use $\sum_j|B_{j,y}(w)|^2=5\sum_s|g_y(w+sc)|^2$.
For each $s,y$ the change
$(r_0,w,b_0)\mapsto(r_0+yc,w+sc+y r_0,b_0-ya)$
is a bijection preserving the score. The $25$ choices of $s,y$ and
the factor $5$ cancel the $125$ in the squared denominator.

\topic{An input with two symbols}
For $\psi=\alpha\ket0+\beta\ket1$ on one site the probability is
\begin{equation}\label{eq:bits}
 P(\psi)=\tfrac45(1-|\alpha|^{10}-|\beta|^{10}).
\end{equation}
Indeed $c=\sum_i x_i$ vanishes only on constant binary words, which
also have $r=0$. For $c\ne0$ there is at most one binary word with given
$c,r,z$. Two would differ by an affine function of $i$. A nonzero slope
would take all five values and a nonzero constant would force both words
constant. Thus $a,b$ are uniform on each occurring $c\ne0,r,z$ and
the score is uniform as well. Equal weights give $P=3/4$.
An affine permutation takes any two distinct symbols to $0,1$. Taking $|\beta|^2\to0$ gives $P/(1-F)\to4$, since $\ket0$ is then
the nearest stabilizer by finiteness.

\section{Uniform success estimates}\label{sec:bounds}

Sample the full labels with probabilities $D^{-2}|f|^2$ for the purpose
of \eqref{eq:mass}. Put
\[
 S=(c,-a),\qquad H=(-r-c,-b),\qquad
 A_u=\langle\psi,W(u)\psi\rangle,\qquad x_u=|A_u|.
\]
Then $h=[S,H]$. The joint character identity is
\begin{equation}\label{eq:joint}
 \E\,\omega^{[u,S]+[v,H]}=\prod_{i\in K} A_{u+i v}.
\end{equation}
In fact the initial change of basis diagonalizes
$\bigotimes_i W(u+i v)$. The Newton coordinates give
$\sum_i X_i=c$ and $\sum_i i X_i=-r-c$ for the five input
words $X_i$.
The midpoint phases cancel by $\sum_i 1=\sum_i i=\sum_i i^2=0$
in $K$. The shifts on the first two Newton coordinates contribute
$a\cdot u_q+b\cdot v_q$ after Fourier transformation. This gives the
displayed exponent before taking the expectation.

At $v=0$ this is the five-copy collective Weyl measurement of
Hinsche, Eisert and Carrasco \cite[Eqs.~(50)--(56), (59)]{hec},
up to character labels. The second family in \eqref{eq:joint} adds
the linear dependence on the copy index. We use the full joint law
to compute success while retaining coherence along the measured line.

The score law is invariant under applying a common
Clifford to all copies. Indeed on Weyls such a unitary induces a
symplectic linear map and an additive phase exponent, by the Weyl
multiplication rule. The phase exponents sum to zero in the product,
so both labels undergo the same symplectic change of coordinates.

\topic{One real moment}
Expand the indicator $S=s$ in symplectic characters and set $v=ks$
in \eqref{eq:joint}. For every $k\ne0$ this gives the same number
\begin{equation}\label{eq:moment}
 T=\E\,\omega^{kh}
 =D^{-2}\sum_{s,u\in E}\omega^{-[u,s]}\prod_{i\in K} A_{u+i k s},
 \qquad P=\tfrac45(1-T).
\end{equation}
Independence of $k$ follows by permuting $i$. Hence $T$ is real, and
the formula for $P$ is Fourier inversion at zero.

\subsection{Upper bounds and the sharp slope}

By invariance we may send a nearest stabilizer to the zero word and
write $\psi=\sqrt F\ket0+\sqrt\delta\,\varphi$ up to global phase,
where $\delta=1-F$ and $\varphi$ is a unit vector orthogonal to $\ket0$.
In $\Psi=\psi^{\otimes5}$ let $\Psi_j$ be the part with exactly $j$
nonzero words. Then $q_j=\|\Psi_j\|^2=\binom5j F^{5-j}\delta^j$.
By \eqref{eq:mass} the success effect is a diagonal projection
in the transformed basis. It annihilates the all-zero input word.
Hence $P\le1-q_0$. This bound holds for any exact five-copy protocol
with a pure nonstabilizer target, since its success effect is a positive
contraction killing stabilizer powers. See also \cite[Cor.~3]{eight}.

Pulling the phase $\omega^h$ back through the Fourier transforms translates
$u,v$ by $r+c,c$ respectively. Thus $T=\langle\Psi,U\Psi\rangle$ for
the basis permutation
\begin{equation}\label{eq:shear}
 (Ux)_i=x_i+i\sum_j x_j-\sum_j j x_j .
\end{equation}
Here and below we identify a basis permutation with its action on words.
The added term leaves both sums unchanged, so the inverse subtracts it.
Both $U$ and $U^{-1}$ take a word with a single nonzero entry to one
with all five entries nonzero. In column $j$ the diagonal is $1$
and the other entries are $\pm(i-j)$. They fix the zero word. Thus
with $Y=\sum_{j=2}^5\Psi_j$, Cauchy--Schwarz gives
\[
 T\ge q_0-\|Y\|^2-2\sqrt{q_1q_5}
 \ge q_0-\sum_{j=2}^5(j-1)q_j=1-5\delta.
\]
The second inequality uses $2\sqrt{q_1q_5}=2\sqrt5 F^2\delta^3\le q_3$.
This proves $P\le4\delta$, sharp by \eqref{eq:bits}.

\topic{The next two terms}
In these coordinates put $p_v=|\varphi(v)|^2$ and
\[
 R=\sum_{v\ne0}p_v p_{2v},\qquad
 L=\operatorname{Re}\sum_{v\ne0}\varphi(v)^2
              \overline{\varphi(2v)^2\varphi(3v)}.
\]
Uniformly in $n$ as $\delta\to0$,
\begin{equation}\label{eq:second}
 P=4\delta-(8+4R)\delta^2-8L\delta^{5/2}+O(\delta^3),
 \qquad 2|L|\le R\le1/4 .
\end{equation}
In $T$ we need only $q_0$, the weight-two diagonal term and the two
terms between weights two and three. All other nonzero terms are
bounded by $\sqrt{q_jq_k}$ with $j+k\ge6$ by the weight-one property.

By cyclic translation take the two nonzero entries $v,w$ at $0,s$.
Away from them the shear adds $i(v+w)-sw$, zero at most once.
To retain weight two we need $v-sw=w+sv=0$. Thus $s^2=-1$ and we
may orient the pair with $s=2$. Then $w=-2v$ and the output has $w,v$
at $1,3$. The product of amplitudes is unchanged. The five rotations
give $5F^3\delta^2 R$, since $-2=2^{-1}$ in $K$.

To reach weight three exactly one original entry must vanish.
Place it at $0$. Now $v=sw$ and $(1+s^2)w\ne0$, so $s=\pm1$.
For $s=-1$ there is no zero off the pair. For $s=1$ we get
\[
 (v,v,0,0,0)\longmapsto(0,2v,3v,0,2v).
\]
Reflection of the copy indices conjugates $U$ to $U^{-1}$ and fixes
each $\Psi_j$. Thus the reverse term is the complex conjugate, and
the five rotations in both directions contribute $10F^{5/2}\delta^{5/2}L$
to $T$. Expand $q_0=F^5$ and use \eqref{eq:moment}.

Multiplication by $2$ partitions the nonzero labels into four-cycles.
On a cycle with masses $a,b,c,d$ in order, put $A=a+c$, $B=b+d$.
Its contribution to $R$ is $AB$. By Cauchy--Schwarz, the squared
modulus of its sum in $L$ before taking real parts is at most
\[
 \Big(\sum_v p_v p_{2v}\Big)\Big(\sum_v p_v p_{2v}p_{3v}\Big)
 = AB(acB+bdA)\le (AB)^2(A+B)/4 ,
\]
where both sums are over the cycle. Sum the modulus bounds using
$A+B\le1$ and $AB\le(A+B)^2/4$. A single basis vector gives $R=0$.
The equal positive superposition on a four-cycle and its negative give
$R=1/4$ and $L=\pm1/8$. Thus the term of order $\delta^{5/2}$ can
have either sign even with the same squared amplitudes.

\subsection{Lower bound from pairs of Weyl directions}

Weyl orthogonality applied to $\rho=\ket\psi\bra\psi$ gives
$\sum_{u\in E}x_u^2=D$. Put
\[
 \mu(u)=x_u^2/D,\qquad b_u=(x_u^2+x_{2u}^2)/2 .
\]
The function $b_u$ is constant on each punctured line, since
$A_{-u}=\overline{A_u}$. A second use of the Weyl basis gives
\[
 \sum_u\mu(u)\omega^{[v,u]}=\tr(\rho W(v)\rho W(v)^\dagger)=x_v^2,
 \qquad
 \Pr_{u\sim\mu}([u,v]=0)=\frac{1+4b_v}{5}.
\]
Indeed conjugation multiplies the Weyl coefficient at $u$ by
$\omega^{[v,u]}$. The last identity averages over multiples of $v$.

The useful distinction in the product in \eqref{eq:moment} is whether
the affine line $u+i s$ consists of commuting labels. On the other
lines a five-cycle bounds the mean square.

\begin{lemma}\label{lem:average}
Put $d(x)=1/2+2x^2$ and $\eta(x)=x/d(x)^3$. Then
\[
 T\le\sum_v\mu(v)\,
          \frac{(1+4b_v)x_v+(1-b_v)\eta(x_v)}5 .
\]
\end{lemma}
\begin{proof}
In \eqref{eq:moment} change $ks$ to a new variable $s$ and average over
the four nonzero multipliers before applying the triangle inequality.
The phase averages to $1$ if $[u,s]=0$ and to $-1/4$ otherwise.
Write $x_i=x_{u+i s}$.

If $[u,s]\ne0$, order the eigenspaces of $W(s)$ cyclically so that
$W(u)$ advances them by one. Let $\psi_j$ be the corresponding
projections and $p_j=\|\psi_j\|^2$. Up to phase $A_{u+i s}$ is the
expectation of $W(u)W(s)^i$. Parseval gives
\[
 \tfrac15\sum_i x_i^2
 =\sum_j|\langle\psi_{j+1},W(u)\psi_j\rangle|^2
 \le\sum_j p_jp_{j+1}\le\tfrac14 .
\]
The last step is the five-cycle case of Motzkin--Straus \cite[Thm.~1]{ms}. Move the masses of two nonadjacent occupied vertices
of the five-cycle to one with maximal neighbor sum. This cannot
decrease the edge sum. Repeating leaves at most two adjacent vertices.

Thus $\prod_i d(x_i)\le1$ by arithmetic--geometric means. Consequently
\[
 \prod_i x_i\le\tfrac15\sum_i x_i^2 x_{i+1}^2 \eta(x_{i+1}),
\]
since the geometric mean on the right is
$\prod_i x_i/(\prod_i d(x_i))^{3/5}$. For $[u,s]=0$ use the same
inequality with $\eta(x)$ replaced by $x$, again by arithmetic--geometric
means. Each adjacent pair ranges bijectively over $E^2$ with bracket
$[u,s]$. The two squared factors supply the two $\mu$ weights.
For second label $v$ the first commutes with probability $(1+4b_v)/5$.
The complementary probability times $1/4$ is $(1-b_v)/5$.
\end{proof}

We use the large commuting set method from stabilizer testing
\cite[Lem.~3.10 and Thm.~3.11, pp.~22--23]{gnw}, \cite[Lem.~67, p.~35]{adis}.
Grouping all powers of a Weyl gives a useful threshold here.

\begin{lemma}\label{lem:collision}
If $b_v,b_w>3/7$, then $[v,w]=0$.
\end{lemma}
\begin{proof}
Suppose they do not commute. Relabel eigenvalues so $W(w)$ advances
the five eigenspaces of $W(v)$ by one. Let $p_i$ be their probabilities,
$C=\sum_i p_i^2=(1+4b_v)/5>19/35$ by Parseval.
For any eigenprojectors $P_0,Q_0$ of these two Weyls,
$P_0 Q_0 P_0=P_0/5$ since all nonidentity powers of $W(w)$
shift the eigenspaces. Hence the sum of the largest outcome probabilities
in the two measurements is at most $1+1/\sqrt5$. Indeed the norm of
$P_0+Q_0$ is bounded by this value, by applying the block Gram matrix
of $(f,g)\mapsto f+g$ on the two ranges and $\|P_0Q_0\|=1/\sqrt5$.
Swap $v,w$ if needed and translate the indices so that
\[
 1/2<C\le p_0=\max_i p_i\le(1+1/\sqrt5)/2,\qquad
 r=p_0(1-p_0)\ge1/5.
\]
For $j=1,2$, Cauchy--Schwarz gives
$x_{jw}\le\sum_i\sqrt{p_i p_{i+j}}$. Split each sum into the two
terms involving $0$ and the three remaining terms. In the Euclidean
norm of this pair of sums the first parts contribute at most
$\sqrt{2r}$. The squared norm of the remaining pair is at most three
times the sum of $p_i p_k$ over unordered pairs of nonzero indices,
each occurring once. Dividing the norm bound by $\sqrt2$ gives
\[
 \sqrt{b_w}\le\sqrt r+\tfrac{\sqrt3}{2}\sqrt{1-2r-C}
 \le \sqrt{1/5}+\sqrt{3/70}<\sqrt{3/7}.
\]
For the second inequality use $C\ge19/35$ and note that the middle
expression decreases for $r\ge1/5$ by differentiation. This contradicts
the hypothesis.
\end{proof}

The factor multiplying $\mu(v)$ in Lemma~\ref{lem:average} is at most
one, since $x_v\le1$ and $\eta(x)\le8x/(1+12x^2)\le2/\sqrt3$ for $x\ge0$.

\begin{lemma}\label{lem:small}
On a punctured line with $b=b_v\le3/7$ the contribution to
Lemma~\ref{lem:average} is at most $7/16$ of its $\mu$-mass.
\end{lemma}
\begin{proof}
For $b\le1/8$ we have $x_v\le1/2$ and the factor is at most
$3/20+2/(5\sqrt3)<7/16$. Otherwise write $x_v^2,x_{2v}^2=b\pm e$
in either order, $e\ge0$. Using the probabilities $p_i$ for $W(v)$,
\[
 e\le \tfrac{\sqrt5}{4}(1-C)=(1-b)/\sqrt5 ,
\]
since the cosines in the two squared Fourier coefficients differ by
$\sqrt5/2$ off the diagonal. Put $H=(b+e)^{3/2}+(b-e)^{3/2}$.
As $d(x)-2x=2(x-1/2)^2$, we have $x^2 \eta(x)\le1/8$. The
$\mu$-weighted average of the factor on this line is at most
\[
 \frac{(1+4b)H+(1-b)/4}{10b}.
\]
For this to be at most $7/16$ it suffices that
\begin{equation}\label{eq:scalar}
 H\le\frac{37b/8-1/4}{1+4b}.
\end{equation}
The right side is concave. On $[1/8,1/3]$ bound $H$ by $(2b)^{3/2}$.
On $[1/3,3/7]$ increase $e$ to $(1-b)/\sqrt5\le b$. Both upper
bounds are convex in $b$, so the endpoints suffice. At $1/8$ and $1/3$
use $1/8<7/32$ and $(2/3)^{3/2}<31/56$. At $3/7$ the square of the
upper bound is
\[
 \frac{6(9+48/5)+2(29/5)^{3/2}}{343}
 <\frac{6(9+48/5)+28}{343}<\left(\frac{97}{152}\right)^2 .\qedhere
\]
\end{proof}

Extend the span of the labels in Lemma~\ref{lem:collision} with
$b_v>3/7$ to a Lagrangian $L$ by adjoining orthogonal vectors.
For $p_\lambda=\langle\psi,P_{L,\lambda}\psi\rangle$,
\[
 \mu(L)=D^{-1}\sum_{v\in L}x_v^2
       =\sum_{\lambda\in L^*}p_\lambda^2\le\max_\lambda p_\lambda\le F.
\]
The equality is Parseval on $L$. Bound the factor on $L$ by one
and use Lemma~\ref{lem:small} line by line outside it. Thus
\[
 T\le\mu(L)+\tfrac7{16}(1-\mu(L))\le(7+9F)/16 .
\]
By \eqref{eq:moment} this proves Theorem~\ref{thm:five}.
The optimal lower coefficient is unknown here.

\section{Why four copies cannot work}\label{sec:lower}

We use Clarke's branch arguments \cite[Lems.~3--5, pp.~7--12]{clarke}
and derive the branch form we need. Compare \cite[Thm.~4, p.~11]{hhg}.
We restrict all four inputs to a smaller common code while
keeping the branch nonzero. Padding alone as in
\cite[Cor.~13, pp.~19--20]{clarke} would only show that some nonstabilizer is missed.

\subsection{From instruments to individual maps}\label{sec:branches}

For $k$ copies, pad unused inputs by discarding them. Truncate after
$N$ steps and count unfinished records as failures. At each step only
finitely many registers are used. Classical choices are measurable
functions of previous records and fresh randomness. For standard
Borel draws one can sample from the conditional laws using independent
uniforms on $[0,1]$, indexed by draw number. Fix these uniforms, including
the choices in any stabilizer mixtures. The remaining finite tree
branches only at Pauli measurements.

Keep discarded registers untouched and measure them in the computational
basis at the end. A refined leaf is a linear map $J$ from $kn$ sites.
Its Choi vector $\sum_x\ket x\otimes J\ket x$ is zero or proportional
to a stabilizer, since it comes from acting on halves of stabilizer
Bell pairs. Indeed a spectral projection of a stabilizer either gives
zero, keeps its checks, or retains their commuting hyperplane and adds
the new check. Removing a measured basis digit preserves the stabilizer
property by \eqref{eq:code}.

\topic{Two consequences of refinement}
For nonzero $J$, tracing out the output of its Choi outer product gives
$(J^\dagger J)^{\mathsf T}$. In \eqref{eq:code} only labels trivial
on the output survive. Transposition preserves the class of code
projectors by complex conjugation of stabilizer eigenbases. Hence
\begin{equation}\label{eq:branch}
 J^\dagger J=\gamma P_{L,\lambda},\qquad \gamma>0,\qquad
 \rank J=5^{kn-\dim L}.
\end{equation}
Such maps also send stabilizers to stabilizer multiples or zero by
contraction of their Choi vectors with conjugate stabilizers.
A rank-one map of this kind has a stabilizer range, as seen by
applying it to a computational basis vector with nonzero image.
If its range contains a nonstabilizer then \eqref{eq:branch} gives
$\rank J\ge5$.

We can also forget the tree entirely. For a fixed output size the
cone generated by pure stabilizer projectors is closed, since it is
finitely generated. After discarding the output on failures, the
unnormalized Choi matrices of the two outcomes belong to their respective
cones. This holds for each depth and seed by refinement and hence after
averaging. It persists as $N\to\infty$. The success Choi matrices increase
in positive order with trace bounded by the input dimension, so they
converge. The complementary failure effects converge as well. This
argument counts only success after finite records.

Decompose each limiting Choi matrix as a finite positive sum of
stabilizer projectors. Absorb the weights in the maps $J$, so that
$\sum_J J^\dagger J=I$ over both outcomes. For every promised power,
exactness for the pure target $\tau$ gives
\[
 \sum_{J\ {\rm success}}\|P_{\tau^\perp}J\psi^{\otimes k}\|^2=0.
\]
Each term vanishes. The promised powers span $\mathcal S_k=\sym^k(\C^V)$.
A functional killing them gives a homogeneous polynomial zero on a cone
of positive volume, hence zero by Fubini and induction on dimension.
Thus for each success map
\begin{equation}\label{eq:pureline}
 J\mathcal S_k\subseteq\C\tau .
\end{equation}
We call a map \emph{productive} if this image is nonzero.

\topic{A larger class}
The rest of the converse uses only this Choi condition. It includes
flagged completely stabilizer-preserving instruments, meaning that each
outcome map tensored with any identity preserves the stabilizer cone.
Indeed apply it to a Bell state. Conversely a stabilizer Choi
decomposition has this property by Bell contraction, also with reference
sites present. Compare the channel criteria in
\cite[Lem.~4.2, p.~8]{sc} and \cite[Lem.~2, p.~6]{hhg}.
Theorem~\ref{thm:lower} and the target restriction in
Theorem~\ref{thm:opt} need this condition only on success. The
probability bound in Theorem~\ref{thm:opt} also uses the complementary
effect. A nonnegative phase-space symbol for that effect suffices.

The positive-measure promise cannot be replaced by an arbitrary
family. On $\alpha\ket0+\beta\ket1$, measure $Z\otimes Z$ on two
copies and keep eigenvalue $\omega$. The surviving vector is
$\alpha\beta(\ket{01}+\ket{10})$. The Clifford
$(x,y)\mapsto(x,x+y)$ splits off $(\ket0+\ket1)/\sqrt2$ with
probability $2|\alpha\beta|^2$. This target is a nonstabilizer
by its two-point support.

\subsection{An obstruction on four ququints}

\topic{Checks forced by a single input site}
Let $n=1$ and suppose $J\mathcal S_k=\C\tau$ with
$\tau$ a nonstabilizer. Write $P=P_{L,\lambda}$ in \eqref{eq:branch}.
Then $\dim P\mathcal S_k=1$ and $P$ kills $g^{\otimes k}$ for every
stabilizer $g$, since $Jg^{\otimes k}$ would otherwise be a stabilizer.
For each of the six Pauli directions $d\in K^2$ up to nonzero scalar
there is a check
\begin{equation}\label{eq:forced}
 u_d\otimes d\in L,\qquad \sum_i (u_d)_i=0,\qquad
 \lambda(u_d\otimes d)\ne0 .
\end{equation}
Here $u\otimes d$ has labels $u_i d$ on the copies. To see this,
take $g$ with $W(d)$ eigenvalue $\omega^j$. Weyls outside this
direction have zero expectation by commutation. Thus
\[
 0=5^{\dim L}\langle g^{\otimes k},P g^{\otimes k}\rangle
   =\sum_{u:\,u\otimes d\in L}
        \omega^{j\sum_i u_i-\lambda(u\otimes d)}
        \quad(j\in K).
\]
If \eqref{eq:forced} failed, the exponent functional
$\lambda(u\otimes d)$ would be a multiple of $\sum_i u_i$ on the
summation space. Some $j$ would give a positive sum.
Isotropy gives $u_d\cdot u_e=0$ for distinct directions.

\topic{Four single-site inputs}
Pad to $k=4$ by measuring any unused copies. Now $\dim L\le3$.
The six vectors $u_d$ lie in $B=\one^\perp\subset K^4$ for the
dot product, where $\one$ is the all-ones vector. This space is
nondegenerate of dimension three. At most three of the vectors can
have nonzero norm square, by orthogonality. The rest span a totally
isotropic subspace, necessarily a line $\langle b\rangle$ since
$2\dim\langle b\rangle\le3$ for such a subspace.
Thus $b\otimes K^2\subseteq L$ and $\lambda$ on this plane is
nonzero. Its kernel direction needs a further check by
\eqref{eq:forced}. These three independent checks span $L$ and all
have zero coordinate sum. Consequently both $X^{\otimes4}$ and
$Z^{\otimes4}$ commute with $P$, where $X=W(1,0)$ and $Z=W(0,1)$.
They preserve $\mathcal S_4$ and would preserve the nonzero line
$P\mathcal S_4$. The relation
$Z^{\otimes4}X^{\otimes4}=\omega^4 X^{\otimes4}Z^{\otimes4}$
rules this out, as in the independent-check case of
\cite[proof of Thm.~1, Case~1, pp.~12--13]{clarke}.

\subsection{Keeping a nonzero branch under restriction}

A branch nonzero on the symmetric space might lose this property on a
smaller code. We first show that at the last step, even a single
nonzero row suffices.

\begin{lemma}\label{lem:row}
No nonzero stabilizer Choi vector on four one-site inputs and any
output defines a map annihilating $\mathcal S_4$.
\end{lemma}
\begin{proof}
Take a nonzero computational output row. It is proportional to a
stabilizer on the four inputs, so its entries on its support are a
common scalar times fifth roots of unity and the support is affine.
Indeed the diagonal checks impose affine equations. Their homogeneous
solution space equals the projection of the stabilizer Lagrangian
onto shift coordinates, by isotropy and dimension. All these shifts
preserve nonvanishing and change each entry by a fifth root.

Vanishing on fourth powers means that on every permutation orbit the
entries sum to zero, by comparing monomials. Since the minimal polynomial
of $\omega$ is $1+X+\cdots+X^4$, the affine support meets each orbit in
a multiple of five points. Write the support as $Ax=c$. Every solution
of minimum Hamming weight $w$ has independent active columns, since a
dependence would let us zero an active entry. Thus at most one such
solution has any given active set. Its orbit meets the support in at
most $\binom4w$ points. Only $w=2$ could allow five.

Write $\alpha,\beta$ for the two nonzero symbols. Join positions $i,j$
if $\alpha A_i+\beta A_j=c$ in some order. Five edges force a triangle
with pairwise independent and hence distinct columns. If $\alpha=\beta$,
two incident triangle edges force equal columns. Otherwise orient from $\alpha$ to
$\beta$. No two triangle edges can share a start or an end. A directed triangle
would be a three-cycle of $y\mapsto(c-\alpha y)/\beta$. A translation
has order dividing five, and any other such affine map is conjugate to
a scalar of order dividing four. This is impossible.
\end{proof}

\begin{lemma}[Common restriction]\label{lem:restriction}
For $n\ge2$ any nonzero stabilizer Choi vector on four $n$-site
inputs and arbitrary output admits a common one-check projection of
its input blocks that keeps it nonzero.
\end{lemma}
\begin{proof}
Write $\Lambda$ for its stabilizer Lagrangian with character $\ell$.
For $u\ne0$ in $E=K^{2n}$ project each input block to the same
$W(u)$ eigenvalue $\omega^j$. Write $a\otimes u$ for the four
labels $a_i u$ with zero output label. Some common $j$ works precisely when
\begin{equation}\label{eq:restriction}
 \ell(a\otimes u)=0
 \quad\text{whenever }a\in B=\one^\perp,\quad a\otimes u\in\Lambda .
\end{equation}
Indeed the squared norm fraction at $j$ is $5^{-4}$ times the
character sum of $\omega^{\ell(a\otimes u)-j\sum_i a_i}$ over
all $a\in K^4$ with $a\otimes u\in\Lambda$. The exponent must vanish
on that space, which is possible precisely under \eqref{eq:restriction}.

For each of the $31$ projective points $[a]$ of $B$, let
$U_a=\{u:a\otimes u\in\Lambda\}$ and $d_a=\dim U_a$.
At most $(4/5)5^{d_a}$ vectors violate \eqref{eq:restriction} for
this point. If $a\cdot b\ne0$, isotropy forces $U_a\perp U_b$
symplectically, hence $d_a+d_b\le2n$. If all $d_a\le n$ the bad
fraction is at most $(4/5)31\cdot 5^{-n}\le124/125$.

Otherwise choose $d_a=d>n$, so $a\cdot a=0$. Of the other points,
five are perpendicular to $a$. All five are anisotropic since $B$
has no totally isotropic plane, hence their dimensions are at most $n$.
The remaining $25$ have dimensions at most $2n-d$. The bad fraction
is therefore at most
\[
 \tfrac45(5^{d-2n}+5^{1-n}+5^{2-d})\le124/125.
\]
Indeed the expression is convex for $n+1\le d\le2n$ and the larger
endpoint value is at $2n$. At least $5^{2n}/125\ge5$ good vectors
remain, including a nonzero one.
\end{proof}

To finish Theorem~\ref{thm:lower}, suppose a nonzero success branch
exists, padding to four copies. Let $I$ be a Clifford encoding into
the eigenspace in Lemma~\ref{lem:restriction}. Applying $I^\dagger$
on each Choi input gives a nonzero stabilizer Choi vector for
$J\overline I^{\otimes4}$, with entrywise conjugation in the Choi
basis. Repeated inputs are still repeated inputs, so the inclusion
of the symmetric image in the target line persists. Iterate to $n=1$.
Lemma~\ref{lem:row} ensures that the resulting map does not annihilate
the symmetric space, contradicting the argument for four single-site inputs.

\begin{proposition}[Fixed mixed targets]\label{prop:mixed}
Theorem~\ref{thm:lower} also holds for any fixed output density
operator $\tau$ outside the convex hull of pure stabilizers.
Here exactness concerns the averaged conditional output.
\end{proposition}
\begin{proof}
Pad to four copies. For the success map $\mathcal E$ write
$\rho_\psi=\ket\psi\bra\psi$. The identity
\[
 \mathcal E(\rho_\psi^{\otimes4})=
 \tr\big(\mathcal E(\rho_\psi^{\otimes4})\big)\,\tau
\]
holds on the promise, hence everywhere by polynomial uniqueness
in the real and imaginary parts after radial extension. This identity
need not hold for the separate terms of a Choi decomposition.

If $\mathcal E\ne0$, keep one nonzero term under the common restrictions
of Lemma~\ref{lem:restriction}, precomposing \emph{every} term by the
same encodings. The identity persists on one-site powers.
Every term $J$ now kills all stabilizer powers. Otherwise the conditional
output on such a power would be a stabilizer mixture.

Let $\Pi_4$ project onto the one-site symmetric fourth power. For each
rank-one $J$, $J\Pi_4J^\dagger$ lies in the stabilizer cone by its range.
For rank at least five, annihilation of stabilizer powers alone forces
\eqref{eq:forced}. The four-input argument above then gives $\dim L=3$.
Thus $P=J^\dagger J/\gamma$ has rank five and commutes with
$X^{\otimes4},Z^{\otimes4}$. On its range these act irreducibly,
since the first cycles all five eigenlines of the second.
Consequently $P\Pi_4P$ is scalar on that range and $J\Pi_4J^\dagger$
is proportional to $JJ^\dagger$, a multiple of a stabilizer code
projector by the other Choi partial trace.

The Haar average of $\rho_\psi^{\otimes4}$ on one site is
$\Pi_4/\tr\Pi_4$. Its output is nonzero by Lemma~\ref{lem:row}
and lies in the stabilizer cone by the preceding argument.
Normalizing gives $\tau$, a contradiction.
\end{proof}

\section{The one-site optimum}\label{sec:optimum}

For $n=1$, a productive success map must fix both collective Pauli values.
Inside a sector, two more checks determine its code. We first classify
these codes, then bound their total weights by testing them at twenty
points of phase space.
 
\subsection{Collective sectors}

Let $A=\one\otimes K^2$ in the five-copy label space.
It is isotropic since $5=0$ in $K$. Its characters are the values of
$S$ from \eqref{eq:joint}, by taking $v=0$ there. Its sector projectors
commute with copy permutations, so they split $\mathcal S_5$ into
orthogonal parts. A suitable common one-site Clifford takes any nonzero character
to the sector
\[
 Z^{\otimes5}=1,\qquad X^{\otimes5}=\omega^a,\qquad a\ne0.
\]
Take its kernel direction to $Z$. Scalar Pauli phases cancel
in fifth powers.

Write $Q(x)=\sum_i x_i^2$ and $C(x)=\sum_i x_i^3$ for $x\in K^5$.
The first constraint requires $\sum_i x_i=0$. Such words, up to
permutation and a common translation, have the six types
\[
 00000,\quad 01234,\quad (0,0,0,h,-h),\quad (0,h,h,-h,-h)
 \qquad (h=1,2).
\]
Types $4+1$ and $3+2$ would be constant, while $2+1+1+1$ replaces one
residue in $01234$ by another, changing the sum. For the other repeated
types translate the triple or singleton to zero. Their $Q$ values
$2h^2,4h^2$ exhaust $K^\times$.

Each type gives one symmetric vector in the trivial sector. This
six-dimensional space is spanned by projections of stabilizer powers.
The five quadratic phases $\omega^{l Q(x)}$ on sum-zero words span the
functions of $Q$, and the constant-word orbit separates the two types at
$Q=0$. Every sector projector is a sum of collective Weyls with scalar
coefficients. Each such Weyl sends a stabilizer power to another
stabilizer power up to phase. Thus the full span of stabilizer powers
is preserved by projection, and every exact success map kills the
trivial symmetric sector.

In the sector $a\ne0$ the distinct-residue type drops out by translation
invariance. The relative coordinates lie in the nondegenerate
three-dimensional dot-product space
\[
 B=\one^\perp/\langle\one\rangle.
\]
Choose a linear section into $\one^\perp$ and use the basis
$\ket{x}_a=5^{-1/2}\sum_u\omega^{-a u}\ket{x+u\one}$, writing $x$
for the chosen representative. This encoding is Clifford by linear
relabeling and a Fourier preparation. The five symmetric modes, up to
normalization, are the stabilizer $\ket{0}_a$ and the vectors
\begin{equation}\label{eq:modes}
 v_q(x)=\one_{\{Q(x)=q\}}\,\omega^{-a C(x)/(3q)}
 \qquad(q\in K^\times).
\end{equation}
Indeed shifting by $u\one$ adds $3uQ(x)$ to $C(x)$ and leaves $Q$
fixed. Project the equal sum of words with $Q=q$, $C=0$ onto the
sector to obtain \eqref{eq:modes}. Each of these four types gives just
one vector for this character. On physical sum-zero words the amplitude
of the encoded mode is exactly $5^{-1/2}\one_{\{Q=q\}}\omega^{-aC/(3q)}$.
In particular it is independent of the section and invariant under
every permutation of the copies.

\subsection{Two relative checks}

Take a productive success map $J$ for a fixed pure nonstabilizer.
Choose a sector projector $P_S$ with $JP_S\mathcal S_5\ne0$.
Since $P_S$ preserves $\mathcal S_5$, this image is still the target
line by \eqref{eq:pureline}. The characters agree on $L\cap A$, since
different eigenvalues of a shared check would give $JP_S=0$.
Sandwiching \eqref{eq:branch} by $P_S$ kills labels outside $A^\perp$.
On the sector
the remaining Weyls act as relative Weyls with labels in
\[
 M=((L\cap A^\perp)+A)/A \ \subseteq\ A^\perp/A=B\oplus B.
\]
Indeed a zero-sum shift acts by translation modulo $\one$ with a
constant phase, and a zero-sum momentum acts by the induced character.
Labels differing by $A$ thus combine without cancellation. The restricted effect is therefore a
positive multiple of a code projector with checks $M$.
The restricted Choi vector is still a stabilizer multiple. The restricted
map has rank at least five since its range contains the target, so
$\dim M\le2$. Its code projection kills $\ket0_a$. In
\eqref{eq:code} only momenta contribute to the expectation there,
so some check $Z(d)$ has nonzero exponent $\alpha$. If this were the
only independent check, the projection would restrict to the plane
$d\cdot x=\alpha$. The plane of differences $d^\perp$ has an
anisotropic vector since $B$ has no totally isotropic plane.
Along a line in that direction $Q$ takes three values, at least two
nonzero. Two projected modes in \eqref{eq:modes} would have disjoint
nonempty supports, contradicting the one-dimensional symmetric image.
Thus $\dim M=2$.

Both input and output codes now have rank five. For the output code,
trace the restricted Choi projector over its input. Decode both codes
with Cliffords and remove fixed digits. The resulting scaled one-site
unitary has a maximally entangled stabilizer Choi vector. Its two
independent checks project bijectively to each side since there is no
local check. The Choi identity then conjugates each input Pauli to a
Pauli, up to phase. Thus the unitary is Clifford and we may test the
target in any Clifford decoding, up to adjoining fixed stabilizer digits.

\begin{lemma}\label{lem:rigid}
The check space $M$ contains $Z(d)$ with nonzero outcome exponent,
$d\ne0$ and $Q(d)=0$. Its shifts span $\langle d\rangle$.
Every label in $M$ of the form $b\otimes e=(e_q b,e_p b)$ lies in
$\langle(0,d)\rangle$. The decoded target is Clifford-equivalent to $M_5$.
\end{lemma}
\begin{proof}
Use the check $Z(d)$ just obtained, restricting to $d\cdot x=\alpha$.

If both checks are diagonal, we restrict to an affine line. Nonconstant
$Q$ on that line takes at least two distinct nonzero values, giving two
nonzero columns of disjoint support in \eqref{eq:modes}. Constant $Q=0$
would give no image. At a constant nonzero value the direction $b$ of
the line is null, meaning $Q(b)=0$. By the six types above any nonzero
null vector of $B$ lifts to a permutation of the five residues, hence
$C(b)=0$. The cubic along the line then has degree at most two and
the output is a stabilizer. All these cases are impossible.

Thus the other check translates by some $b\ne0$ with $b\cdot d=0$.
Write the plane as $x=x(s)+t b$ with $x(s)$ affine and $s,t\in K$.
After decoding, the four columns are
\begin{equation}\label{eq:table}
 D_q(s)=\sum_{t\in K}
 \omega^{R t^2+(U s+V_0)t}\,v_q(x(s)+t b)
\end{equation}
up to a common scalar. Indeed if the translating label is $(b,f)$
with exponent $\beta$, its normalized eigenbra on this line has entries
\[
 5^{-1/2}\omega^{-(f\cdot b)t^2/2+(\beta-f\cdot x(s))t}.
\]
This follows by shifting $t$ by one in the eigenvector equation.
The readout is Clifford, using a quadratic phase and a Fourier gate.
In particular $f$ proportional to $d$ gives $U=0$. The table must
have rank one.

Suppose $Q(b)\ne0$. Completing the square gives
$Q(x)=Q(b)(t+\ell(s))^2+r(s)$. Here $r$ is nonconstant. It is the
norm square along the line $d\cdot x=\alpha$ in the nondegenerate
plane $b^\perp$. A line of constant norm there would have a null
direction perpendicular to its base point, hence pass through zero.
In row $s$ the nonzero columns are exactly
\[
 \big(r(s)+\{0,Q(b),-Q(b)\}\big)\setminus\{0\},
\]
since two fifth roots cannot cancel. Distinct translates of this
three-element set remain distinct after removing zero. This contradicts
rank one.

We may now permute the copies so $b_i=i$. Use fresh relative coordinates, with section
\[
 x_i=t i+y i^2-z i^3,\qquad Q(x)=2zt-y^2,\qquad
 C(x)=-3y(t^2+z^2).
\]
The identities follow by summing powers of $i$. As $b\cdot x=z$ and
$d\cdot b=0$, the plane constrains only $y,z$. For $z\ne0$ and
$q\ne0$ the unique contributing $t$ and its exponent in $v_q$ are
\begin{equation}\label{eq:unique}
 t=\frac{q+y^2}{2z},\qquad
 \frac{a y(t^2+z^2)}{q}=\frac{a y(q+2y^2)}{4z^2}.
\end{equation}
We used $y^5=y$ and $z^4=1$. In these rows all entries are fifth roots.
Rank one forces the coefficients of $q^2$ and $q$ in the total exponent
to be independent of the row, since two rows differ by a constant phase
at all four nonzero $q$ and the degree is at most two.

If $d$ is not parallel to $b$, set $z=s$, $y=k s+l$ with $l\ne0$,
and use $s\ne0$. The coefficient $R/(4s^2)$ forces $R=0$.
The coefficient of $q$ is then
\[
 \frac{a(k s+l)+2s(U s+V_0)}{4s^2},
\]
which cannot be constant on $K^\times$ because $al\ne0$. Thus $d$
is parallel to $b$. Rescale so that $d=b$, $z=\alpha$, $y=s$.
Now constancy of the coefficient of $q$ in
\eqref{eq:table}--\eqref{eq:unique} forces $R=0$ and
$U=-a/(2\alpha)\ne0$. The remaining phase as a function of $s$ is
cubic with leading coefficient $a/(4\alpha^2)$. Removing lower terms
and rescaling as in Section~\ref{sec:decoder} yields $M_5$. As $U\ne0$,
the second momentum is independent of $b$. Adding a multiple of the
label $(0,b)$ cannot make the momentum parallel to the shift.
This proves the assertion about $b'\otimes e$.
\end{proof}

\subsection{All attainable success effects}\label{sec:effects}

Return to the full branch. Each forced check \eqref{eq:forced} lies
in $A^\perp$ and projects to a label of the form $b'\otimes e$ in
$M$. By Lemma~\ref{lem:rigid} for the five directions other than $Z$
this projection is zero. Those checks are collective, and two already
span $A$. Thus $A\subseteq L$ for every branch contributing on
$\mathcal S_5$. In particular its effect is supported in one collective
sector. Reading the sector first preserves the success probability on
every symmetric input. Branches that killed the whole symmetric space
still kill each symmetric sector.

\topic{Coordinates for the effects}
In each nontrivial sector $S$ fix the common Clifford used above.
Return vectors to the physical sector by the inverse Clifford and
understand this identification throughout. Put $w_{S,q}=v_q/\sqrt{N_q}$
in the sector basis, where $N_q=\|v_q\|^2$. In \eqref{eq:unique} there
are $20$ solutions with $z\ne0$ for every $q\ne0$. At $z=0$ there are
ten more if $q$ is a square and none otherwise. Thus $N_q=30$ for
squares and $20$ for nonsquares. For $j\in K$ put
\[
 e_{S,j}=\sum_{q\ne0}\frac{\omega^{-jq}}{\sqrt{N_q}}\,w_{S,q}.
\]
The four $w_{S,q}$ are orthonormal. In particular $\|e_{S,j}\|^2=1/6$.

Let $\Pi$ project onto $\mathcal S_5$. For a target Clifford-equivalent
to the padded cubic, the possible success effects $E_{\rm ok}$ satisfy
exactly
\begin{equation}\label{eq:box}
 \boxed{\displaystyle
 \Pi E_{\rm ok}\Pi=4\sum_{S\ne0}\sum_{j\in K}
     t_{S,j}\ket{e_{S,j}}\bra{e_{S,j}},
 \qquad 0\le t_{S,j}\le1 .}
\end{equation}
The $24\cdot5$ parameters vary independently. For any other pure
nonstabilizer target the only possible compression is zero by
Lemma~\ref{lem:rigid} and the output decoding argument.

\topic{A single code}
Use the permutation $d$ of the five digits from Lemma~\ref{lem:rigid}
as index vector in place of $(i)_i$. In the full coordinates
\[
 x=u\one+t d+y d^2-z d^3+\nu d^4
\]
powers are entrywise. In the sector $\nu=0$, the $u$ ket has amplitudes
$5^{-1/2}\omega^{-au}$, and $z=d\cdot x$, $y=-d^2\cdot x$.
The two relative checks require $z=\alpha\ne0$ and the Fourier bra in
\eqref{eq:table} with $R=0$, $U=-a/(2\alpha)$, $V_0=2\alpha j$
for some $j$. The normalized partial isometry decoding the relative
code acts by
\[
 (D_{\alpha,j}\xi)(y)=5^{-1/2}\sum_t
       \omega^{(Uy+2\alpha j)t}\xi(t,y,\alpha).
\]
It kills the constant-word mode. Substitution of \eqref{eq:unique}
gives
\begin{equation}\label{eq:branchcomp}
 (D_{\alpha,j}w_{S,q})(y)=
 \frac{\omega^{a y^3/(4\alpha^2)+j y^2}}{\sqrt5}\,
 \frac{\omega^{jq}}{\sqrt{N_q}} .
\end{equation}
Hence the bare projector of this code compresses to
$\ket{e_{S,j}}\bra{e_{S,j}}$. Neither $\alpha$ nor the permutation
appears in the compression. There are no relative phases from
permuting copies, by the physical formula after \eqref{eq:modes}.

\topic{A bound on the sum of weights}
Write $R_0\ket x=\ket{-x}$. Use the phase points of Gross
\cite[Thms.~6--7 and Lem.~9, pp.~5--6]{gross}, with the symbol
\[
 \sigma_B(x,p)=\tr\big(W(2x,2p)R_0 B\big).
\]
The single fixed basis word gives
$\sigma_{W(q,s)}(x,p)=\omega^{s\cdot x-p\cdot q}$. Thus $\sigma_I=1$,
and by \eqref{eq:code} a code projector has symbol the indicator of
$s\cdot x-p\cdot q=\lambda(q,s)$ for all its checks. After the common
Clifford for this sector, all effects in the Choi decomposition,
including failures, are still weighted code projectors summing to $I$.
Their symbols are nonnegative and sum to one at each point. In fact,
it suffices that the success map have a stabilizer Choi decomposition
and the complementary effect have nonnegative symbol. Clifford
conjugation permutes phase points by \cite[Thm.~7]{gross}.

For the code just described the equations are
\[
 \nu=0,\qquad \one\cdot p=-a,\qquad z=\alpha,\qquad
 d\cdot p=-Uy-2\alpha j .
\]
Indeed, momentum in the displayed position basis is obtained by
multiplying by the transpose of its basis matrix. The last check shifts
$t$ by one with phase $-Uy$ and has eigenvalue $\omega^{2\alpha j}$.

The label $j$ does not depend on the lift of the null line.
Write $d'=s d+b\one$ with $s\ne0$. On the same support,
$\alpha'=s\alpha$, $y'=s^2y-2sb\alpha$ and $U'=U/s$. Thus
\[
 d'\cdot p=s(d\cdot p)-ab=-U'y'-2\alpha'j.
\]
This equation determines $j$ uniquely. Changing a relative
representative from $x$ to $x+c\one$ multiplies its sector ket
by $\omega^{ac}$ and the mode coefficient in \eqref{eq:modes}
by $\omega^{-ac}$. Hence the physical compression and the
phase-point test use the same label in every section.

Fix $j$. Choose distinct positions $l,m$ uniformly in order and let
$\epsilon_l$ denote a coordinate vector. Test all the codes at
\begin{equation}\label{eq:points}
 x=\epsilon_l-\epsilon_m,\qquad
 p=-\tfrac a2(\epsilon_l+\epsilon_m)-2j x .
\end{equation}
For \emph{any} such permutation $d$, the collective equations hold and
$z=d_l-d_m$ is uniform on $K^\times$. Whenever $z=\alpha$ we have
$y=-\alpha(d_l+d_m)$ and
\[
 d\cdot p=-a(d_l+d_m)/2-2j\alpha=-Uy-2\alpha j .
\]
Each bare projector for this $S,j$ therefore has mean symbol $1/4$.
The sum of its weights $\gamma$ from \eqref{eq:branch}, over all such
maps, is at most four. This proves the inclusion in \eqref{eq:box},
with no restriction on the order or adaptivity of Pauli measurements.

\topic{Realization and uniqueness}
Read $S$, reject zero and rotate as above. Fix $d_i=i$. Read
$z=\alpha$, reject zero, apply the phase $Uyt$ and Fourier transform
$t$. Its outcome is $2\alpha j$. By \eqref{eq:branchcomp}, removing
$j y^2$ and rescaling the cubic gives $M_5$. Apply the desired Clifford
encoding and retain this record with probability $t_{S,j}$. Forgetting $\alpha$
after correction gives the factor four in \eqref{eq:box}.
This proves attainability even in the operational model.

The five matrices for fixed $S$ are linearly independent. Their
$(q,q')$ entries, after multiplication by $\sqrt{N_qN_{q'}}$, are
$\omega^{j(q'-q)}$. These differences run over $K$, so Fourier
inversion recovers all five coefficients. Even the probabilities on
pure powers determine the compression. After homogeneous extension
their coefficients in the amplitudes and their conjugates are its
entries in the symmetric occupation basis up to nonzero multinomial
factors. These monomials are independent by changing to real and
imaginary coordinates.

\topic{The optimum}
Keeping all records with $z\ne0$ realizes the largest element in
positive order. In the rotated sector $c=0$, $h=ar$, and $z=-r$.
Thus this is the decoder's success event. Common Clifford covariance
of the joint eigenspaces in \eqref{eq:joint} gives the same conclusion
in the original sector. The zero sector contributes nothing.

By Fourier orthogonality the eigenvalues at the optimum are $20/N_q$
on the modes and zero on the remaining directions. On $\mathcal S_5$
the spectrum is therefore $0,2/3,1$ with multiplicities $30,48,48$.
The Haar fifth moment is $\Pi/\binom95=\Pi/126$, as one sees by
integrating the monomials of a normalized complex Gaussian vector.
Consequently the mean success is
\[
 \frac{1}{189}\sum_{S\ne0,j}t_{S,j}\ \le\ \frac{40}{63},
\]
with equality precisely for the largest compression. This proves
Theorem~\ref{thm:opt}.

\topic{Scope of the classification}
Section~\ref{sec:branches} only requires exactness on $\psi^{\otimes5}$
for a set of one-site vectors $\psi$ of positive Haar measure.
By \eqref{eq:pureline} the operator comparison and exactness extend
to any joint state supported on $\mathcal S_5$. Compare
\cite[Cor.~4, p.~5]{rl}. A tensor power of a mixed state need not
have this support.

Success outside $\mathcal S_5$ alone says nothing about the target.
For example, project onto the stabilizer
$5^{-1/2}\sum_t\omega^t\ket{(0,1,2,3,4)+t\one}$ and prepare $\ket0$
on that outcome. The five words are permutations of one another,
so their phased sum is orthogonal to every pure power. This outcome
can occur on a nonsymmetric input, while the exactness condition on
powers is vacuous for every designated target.

\topic{Why the complementary effect matters}
Suppose only the success map has to be completely stabilizer-preserving.
The box can then fail. In the sector $a=1$ above, fix $j=0$ and let
$Q_d$ sum the four bare projectors in \eqref{eq:branchcomp} over
$\alpha\ne0$ for the permutation $d$. They are orthogonal, so $Q_d$
is a projector. Take $d=(0,1,2,3,4)$ and $d'=(0,1,2,4,3)$.

In relative coordinates every vector in the range of $Q_d$ has
constant modulus on each line parallel to $d$, by the Fourier bra
defining $D_{\alpha,0}$. Each such line meets $d'\cdot x=0$ once,
since $d\cdot d'=4$. The projector $Q_{d'}$ kills that plane, so
$\|Q_{d'}Q_d\|\le2/\sqrt5$. The two-subspace Gram bound used in
Lemma~\ref{lem:collision} gives
\[
 \gamma(Q_d+Q_{d'})\le I,\qquad
 \gamma=(1+2/\sqrt5)^{-1}>1/2 .
\]
Scale the eight corrected Kraus operators for these codes by
$\sqrt\gamma$ and take $I-\gamma(Q_d+Q_{d'})$ as the failure effect. The
success map is exact and has a stabilizer Choi decomposition. Yet its
compression is $8\gamma\ket{e_{S,0}}\bra{e_{S,0}}$, outside
\eqref{eq:box} by independence. Indeed the failure symbol averages
$1-2\gamma<0$ on \eqref{eq:points}. This example concerns membership
in the box alone.

\topic{An operational reading of the bound}
For a finite deterministic adaptive tree there is another way to see
the factor four. Defer discards as in Section~\ref{sec:branches}.
Precompose \emph{every} prefix with the Clifford
encoding of the relative space into the fixed sector, including the
inverse common Clifford. The effects now act on $\C^B$. Before the
first informative readout a nonzero prefix has effect $cI$.
Indeed, trace its stabilizer Choi projector against the next Pauli
eigenprojector. Only labels with output in that Pauli direction survive.
Modulo the labels with zero output this adds at most one generator.
Thus either all child effects remain scalar or the readout adds one
common nontrivial input check, with only its eigenvalue depending on
the outcome. Read commuting Paulis one at a time.

Every productive descendant must retain this check, since its effect
is bounded by the child effect and the check acts as a scalar on its
code. Its shift, or its momentum if the shift is zero, fixes the null
line by Lemma~\ref{lem:rigid}. Permute that line to $d_i=i$ once for
the entire prefix. The twenty projectors indexed by $\alpha,j$ are now
orthogonal on the relative space, by the $z$ readout and Fourier
orthogonality in $t$. Each can carry total weight at most $c$ below
the prefix. The prefixes just before first information are disjoint
and their $c$ sum to at most one. Every productive path reaches one,
since its relative effect has rank five. Summing over the four values
of $\alpha$ gives the claimed bound for each $j$. Compressing at the
outset is essential here, since a collective readout adds a check on
the full space while giving no information in a fixed sector.

\newpage
\subsection{The largest one-site probability}\label{sec:peak}

\begin{proposition}\label{prop:peak}
At one input site no exact five-copy protocol for a fixed pure
nonstabilizer can succeed with probability above $3/4$ on any pure input.
The decoder attains $3/4$ on every equal-weight two-symbol input and
on every unit vector $(0,x,y,-y,-x)$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:opt} it suffices to bound the decoder.
We give an integer sum of squares certificate. For amplitudes $z_i$ let
$N=\sum_i|z_i|^2$ and extend the shear overlap $T$ in \eqref{eq:shear}
homogeneously to unnormalized inputs. For words $u,v$ write
\[
 [u\mid v]=\prod_{a=1}^{|u|} z_{u_a}
             \prod_{b=1}^{|v|}\overline{z_{v_b}},
\]
with repetitions counted. A subscript $s,d$ replaces each digit $i$ in
such a polynomial by $s+di$ in $K$. Let $\chi(1)=\chi(4)=1$ and
$\chi(2)=\chi(3)=-1$. Define
\begin{align*}
 A&=\sum_{d\ne0}\chi(d)\big([0112\mid4]+[1114\mid2]\big)_{0,d},\\
 B&=\sum_{d=\pm1}\big(2[0012\mid3]+[0113\mid0]+[1113\mid1]-[1123\mid2]\\
  &\hspace{83pt}{}-[1133\mid3]-[1134\mid4]-[2233\mid0]\big)_{0,d},\\
 C&=3[000\mid00]+6\sum_{1\le i<j\le4}[0ij\mid ij]\\
  &\quad+\sum_{d\ne0}\big(-2[001\mid01]-[011\mid11]+8[112\mid04]+4[114\mid33]\big)_{0,d}.
\end{align*}
Then
\begin{equation}\label{eq:peak}
 48T-3N^5=\sum_{s\in K}
 \big(80|A_{s,1}|^2+40|B_{s,1}|^2+40|B_{s,2}|^2+5|C_{s,1}|^2\big).
\end{equation}
For reproducibility the following is the full coefficient check. Use
two integer arrays indexed by pairs of sorted five-letter words, initially
zero. Write $[u]$ for sorting and $G$ for the matrix in \eqref{eq:shear}.
\begin{enumerate}
 \setlength{\itemsep}{.2em}
 \item For each $u\in K^5$ add $48$ at $([u],[Gu])$ in the first
 array and subtract $3$ at $([u],[u])$.
 \item For each square of weight $w$ in \eqref{eq:peak}, take all
 ordered pairs of its terms $a[u\mid v]$, $b[r\mid t]$ after the
 indicated digit changes. Add $wab$ at $([ut],[vr])$ in the second
 array, where juxtaposition concatenates words.
\end{enumerate}
The two arrays agree in all $126^2$ entries, with $446$ nonzero.
This finite expansion is also supplied as a short exact check.
Thus $T\ge1/16$ on unit vectors and $P\le3/4$ by \eqref{eq:moment}.
Equality follows from \eqref{eq:bits} for equal weights. For the indicated
odd vectors substitute $z_0=0$, $z_{-i}=-z_i$ into the squares.
Each polynomial vanishes. By scaling the digits and using oddness,
it suffices to check shifts $0,1,2$ with $d=1$.
\end{proof}

The restriction to one site matters. By \eqref{eq:shear}, $T$ multiplies
on tensor products. A block of two balanced binary states therefore gives
$P=\tfrac45(1-16^{-2})=51/64$.
More generally, on $n$ balanced binary factors we have $T=16^{-n}$
and $F=2^{-n}$. Indeed, a stabilizer with affine support of dimension
$m$ has constant modulus $5^{-m/2}$ there. At most $2^m$ binary words
lie in this support, by projecting onto $m$ independent coordinates.
Its squared overlap is at most $2^{-n}(4/5)^m$, with $2^{-n}$ attained
by the zero word. Thus no uniform lower coefficient for this decoder
can exceed $4/5$.

\newpage
\section{An advantage from choosing the cycle}\label{sec:adaptive}

The decoder needs only one symmetry. In Section~\ref{sec:decoder} the
assumption of identical copies enters the amplitude proof solely through
cyclic invariance of $\Phi$. A measurement that reveals an ordering of the
copies can preserve the corresponding cycle without preserving all
permutations. We use this freedom on two sites.

\subsection{The modified instrument}

Write $x_i,y_i$ for the two digits of copy $i$. Begin by measuring the
collective labels $c,a$ from Section~\ref{sec:decoder}. These are the
commuting collective Paulis in \eqref{eq:joint}. Their projectors commute
with every permutation. On every sector except
\begin{equation}\label{eq:special}
 c=(0,0),\qquad a=(1,0)
\end{equation}
run the decoder unchanged. Equivalently one may repeat the decoder
from the start, since its first measurements read these same labels.

In \eqref{eq:special} measure the four differences $y_i-y_0$ for
$i=1,\ldots,4$ by diagonal Paulis. They commute with the sector checks.
There are three cases.
\begin{enumerate}
 \setlength{\itemsep}{.2em}
 \item If the five $y_i$ are equal, retain the original order.
 \item If all are distinct, give copy $i$ the new index $y_i-y_0$.
 \item In every other case declare failure.
\end{enumerate}
Run the decoder in the retained or new order. In the second case the
allowed second-site words in that order are exactly $y'_k=k+u$,
$u\in K$. A cyclic shift merely changes $u$. The difference projector
is therefore invariant under this cycle, as it is in the first case.
The premeasurement state is permutation invariant. Applying this
projector therefore leaves a vector fixed by the chosen cycle,
giving exact output on every input power. No individual $y_i$ was read.

The original test in \eqref{eq:special} is $\sum_i i x_i\ne0$ by
\eqref{eq:score}. In the distinct case it becomes $\sum_i y_i x_i\ne0$,
since $\sum_i x_i=0$. Both tests depend only on the words modulo
common translation of each digit. This makes the change in probability
particularly simple to compute.

\subsection{A seven-term input}

Let $\psi_{xy}=A(x,y)/\sqrt{52}$, with the following nonzero entries.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}
\toprule
$(x,y)$ & $(0,0)$ & $(1,1)$ & $(2,2)$ & $(2,4)$ & $(3,1)$ & $(3,3)$ & $(4,3)$\\
$A(x,y)$ & $4$ & $1$ & $-\omega^3$ & $4\omega^2$ & $-\omega^4$ & $4$ & $\omega^3$\\
\bottomrule
\end{tabular*}
\end{center}
For this input the increase in probability is exactly
\begin{equation}\label{eq:gain}
 \Delta=\frac{4(3856\sqrt5-6544)}{5\cdot52^5}>0 .
\end{equation}
We give the count. A pair of sum-zero words $x,y$, modulo translations
$(x_i,y_i)\mapsto(x_i+u,y_i+v)$, has probability mass in
\eqref{eq:special} equal to
\begin{equation}\label{eq:classmass}
 \frac{1}{25\cdot52^5}
 \left|\sum_{u,v\in K}\omega^u\prod_i A(x_i+u,y_i+v)\right|^2 .
\end{equation}
Indeed the collective Fourier bra has entries $\omega^u/5$ on this
orbit of size $25$. Henceforth suppress the common denominator.

\topic{Counting the original passes}
For a nonconstant sum-zero $x$, its class in $B$ is nonzero. In a
uniform random ordering the digit vector $(i)_i$ runs uniformly over
the six null directions, up to scaling and translation. The fraction
passing is $1$, $2/3$ or $5/6$ as $Q(x)$ is a nonsquare, a nonzero
square or zero. For $q\ne0$ the six types in Section~\ref{sec:optimum}
give a single permutation orbit of $N_q$ relative words at fixed $q$.
Random ordering is uniform on this orbit, with $20$ words passing
by Section~\ref{sec:effects}. For the last case, a null direction is orthogonal
only to itself among null directions, since $B$ has no totally isotropic
plane. All orders have the same squared sum in \eqref{eq:classmass}.

\topic{One line}
The support lies on $y=x$ and $y=2x$. A nonconstant word on one line
can translate within the support only along that line. Otherwise its
translated line meets the support in at most one point. Neither line
is full, so the distinct case cannot occur. Constant words change
nothing. By the six types in Section~\ref{sec:optimum}, the remaining
words on $y=lx$ have $5-2j$ copies of $t$ and $j$ each of $t\pm h$,
$j,h\in\{1,2\}$. There are respectively $20,30$ orders for $j=1,2$,
of which $20$ pass in either case. All are now rejected.
With $A_t=A(t,lt)$ the loss per $(j,h)$ is
\[
 20\left|\sum_{t\in K}\omega^t A_t^{5-2j}
                      A_{t+h}^{j} A_{t-h}^{j}\right|^2.
\]
For either slope the four squares, in lexicographic order of $(j,h)$, are
\[
 24-8\sqrt5,\quad 0,\quad 640+128\sqrt5,\quad 6144-2048\sqrt5 .
\]
For example, on the first line the four sums are
$-4(\omega+\omega^4)$, $0$, $16(\omega^2-1)$ and
$64(\omega+\omega^3)$. The loss per line is $136160-38560\sqrt5$.

\topic{Both lines}
The two zero-sum equations force the nonzero first digits on each
line to sum separately to zero. Each occupied line needs two distinct
nonzero points. A translation carrying both points into the support
must be parallel to their line, since any other parallel copy meets
the support at most once. Applying this to both lines leaves only
the zero translation in \eqref{eq:classmass}. A pair must be $23$, and a triple is $113$ or
$122$ on the first line, $442$ or $433$ on the second. This leaves the
following complete count, with the origin listed on the first line.
\begin{center}
\small\renewcommand{\arraystretch}{1.07}
\begin{tabular}{@{}ccrrrrr@{}}
\toprule
$y=x$ & $y=2x$ & Orders & Old passes & New passes & Square & Change\\
\midrule
$023$&$23$ &120&80&120&4096&$+163840$\\
$113$&$23$ &60 &40&0&256&$-10240$\\
$122$&$23$ &60 &60&0&16&$-960$\\
$23$&$442$ &60 &40&0&256&$-10240$\\
$23$&$433$ &60 &60&0&16&$-960$\\
\bottomrule
\end{tabular}
\end{center}
Only the first row has distinct second digits, with $\sum_i y_i x_i=4$.
The net change is $141440-2(136160-38560\sqrt5)$ before restoring
the denominator. This proves \eqref{eq:gain}.

For $n>2$ make the same change when $c=0$ and the first two entries
of $a$ are $1,0$, using the second site to order all copies. Padding
the example by zero sites preserves the gain, since the extra digits
contribute nothing to the score and their Fourier labels are unrestricted.
Mix the modified circuit equally with the original. This gives at least
$9(1-F)/40$ on every input and gains $\Delta/2$ on the example.
This proves Theorem~\ref{thm:adapt}.
The change can also cost probability. On the equal superposition of
$(0,0),(1,1),(4,4)$ only the first line occurs. The triple with
$t=0,h=1$ has positive mass and is lost. Whether some other instrument
is pointwise optimal remains open.

\newpage
\section{Yield on a Haar-random block}\label{sec:haar}

\begin{proposition}\label{prop:haar}
For the circuit of Theorem~\ref{thm:five} on a Haar-random pure block,
\[
 \E P=\frac45\left(1-\frac{11D+49}{(D+2)(D+3)(D+4)}\right),
 \qquad \operatorname{Var}P\sim\frac{496}{5D^5}.
\]
In particular $D^2(4/5-P)\to44/5$ in mean square. The variance order
$\Theta(D^{-5})$ has an analytical proof. The leading constant and
exact variance below use a finite count.
\end{proposition}

\begin{proof}
Let $G_{ij}=\delta_{ij}+i-j$ over $K$ as in \eqref{eq:shear}.
The Haar moment of order $m$ is the sum of copy permutations divided
by $D^{\overline m}=D(D+1)\cdots(D+m-1)$. Thus
\[
 \E T=A(D)/D^{\overline 5},\qquad
 A(D)=\sum_{\pi\in S_5} D^{\dim\ker(G-\pi)},
\]
since each trace counts fixed words, with one linear system per site.

\topic{Counting the first moment}
For $c=\sum x_i$ and $l=\sum i x_i$ we need
$x_{\pi(i)}-x_i=ic-l$. Suppose $\pi$ has $m\ge2$ cycles.
Summing on each cycle yields $l=\beta c$, with $\beta$ the mean of
its indices in $K$. If these means differ, $c=l=0$, and the $m$
cycle constants satisfy two independent equations. The nullity is $m-2$.
If all means coincide it is $m$. Indeed, for each $c$ the difference
equations leave one constant per cycle. Impose $\sum x_i=c$, one
independent equation. Then $\sum i x_i=\beta c$ follows for $c\ne0$
by summing the differences of squares and using $\sum(i-\beta)^2=0$.
For $c=0$ it follows by constancy on cycles.
All $50$ permutations with exactly two cycles have equal means. With at least three
cycles the only equal-mean cases fix one point and pair the other four
by reflection about it, giving five of the $35$ permutations with three cycles.
There are also ten transpositions and the identity.

For a single cycle list its entries $d_0,\ldots,d_4$ in order.
Set $s=\sum k d_k$. Summing the successive increments $d_k c-l$
from an arbitrary starting value gives $\sum x_i=-sc$ and
$\sum i x_i=-sl$, since $\sum d_k=\sum d_k^2=0$.
Thus the nullity is three for $s=-1$ and one otherwise.
Start at $d_0=0$. With $d_1=1$ the six orders of $2,3,4$ in
lexicographic order give $s=0,4,4,2,2,1$. Each nonzero value has
exactly one rescaling of the digits giving $s=-1$.
Consequently $A(D)=49D+60D^2+11D^3$, proving the mean.

\topic{Fluctuations}
For $\E T^2$ replace $G$ by $G\oplus G$ and $5$ by $10$ in the trace
formula. Group permutations by the number $k$ of columns crossing from
each block to the other. For $k=0$ the numerator contribution is $A(D)^2$.
For $k=1$ it is $25A(D)^2/D$. Swapping the destinations of one column
per block increases the rank of the difference matrix by exactly one.
The remaining columns still span the old image since the columns in
each block summed to zero. The new columns have opposite nonzero block
sums and together add one dimension.

All crossing permutations give rank at least five. For $k=1,2$ the
uncrossed columns in each block include two cyclically consecutive
indices. Those two columns of $G$ remain independent after subtracting
any two unit columns. The entrywise ratios for columns $0,1$ are
$4,1,2,4,3$, so even the three untouched rows preclude proportionality.
A crossed column adds another dimension by its block sums.
For $k=3,4$ projection onto the first block gives $k$ coordinate axes
and, for $k=3$, at least one more dimension because an uncrossed column
has at least four nonzero entries. An uncrossed second-block column
is nonzero in the kernel of this projection. For $k=5$ the projection
is surjective. Rank five occurs already for the exchange
$(x,y)\mapsto(Ry,Rx)$ with $(Rx)_i=x_{-i}$, since $RGR=G^{-1}$.

Hence the remaining $k\ge2$ terms sum to a polynomial of degree five
with positive leading coefficient. Since
$D^{\overline{10}}/(D^{\overline5})^2=1+25/D+O(D^{-2})$,
the $k=0,1$ contributions together differ from $(\E T)^2$ by
$O(D^{-6})$. This proves the order and the mean-square limit.

\topic{Exact variance by enumeration}
For each of the $10!$ permutation matrices $\pi$ row-reduce
$G\oplus G-\pi$ over $K$ and increment $b_r$ at nullity $r$.
The only nonzero counts are
\[
 (b_1,\ldots,b_6)=(1258880,1744301,551020,69978,4500,121).
\]
Hence, with $B(D)=\sum_r b_r D^r$,
\[
 \operatorname{Var}P=\tfrac{16}{25}\left(
 \frac{B(D)}{D^{\overline{10}}}
 -\frac{A(D)^2}{(D^{\overline5})^2}\right).
\]
The degree-five coefficient left after cancellation is
$4500-2\cdot11\cdot60-25\cdot11^2=155$, giving $16\cdot155/25=496/5$.
In particular $\operatorname{Var}P=340/81081$ at $D=5$.
\end{proof}

\topic{An input above the limiting mean}
The limit $4/5$ is no upper bound on individual inputs. On two sites
take the six points
\[
 C=\{(x,y)\in K^2:x^2+2y^2=1\}
   =\{(\pm1,0),(\pm2,\pm1)\},
\]
with independent signs. Give each amplitude $1/\sqrt6$, except for
$-1/\sqrt6$ at $(1,0)$. In the shear overlap each supported word
contributes $0$ or $\pm 6^{-5}$. The following small count gives
\[
 T=(6-60)/6^5=-1/144,\qquad P=29/36.
\]
For each $u\in C^5$ compute $v_i=u_i+i\sum_j u_j-\sum_j j u_j$
in $K^2$. Skip the word if any $v_i$ lies outside $C$.
Of the $6^5$ words, six constant words remain with positive sign.
The other $60$ remaining words have multiplicities $3,3,1,1,1,1$
in the concatenation $(u,v)$, in some order. Thus the distinguished
point occurs an odd number of times in every one of them.

\section*{Verification}
The accompanying Lean 4 proof covers the amplitude factorization in
\eqref{eq:amplitude} with its common scalar omitted, the Born sum with
denominator $125D^2$, the cubic's squared norm and nonstabilizer property,
rejection of stabilizers, \eqref{eq:bits}, both upper bounds in
\eqref{eq:bounds} and sharpness of the slope $4$. It proves the lower
bound with coefficient $2/5$. The stronger $9/20$ uses the hand estimate
on noncommuting lines in Section~\ref{sec:bounds}. For the upper slope
Lean uses a tight frame of Weyl translates. A separate weaker estimate
in the sources uses \cite[Prop.~3, Eq.~(8)]{hz}.

Lean checks the matrix cube in Section~1, the field identity
$h=-3\kappa\iff -2h=\kappa$ and the $P/4$ share on identical copies.
Written arguments cover the Fourier sign, comparison of effects, gate
implementation, expansion \eqref{eq:second}, Theorems~\ref{thm:lower}--\ref{thm:adapt},
Proposition~\ref{prop:mixed}, the Haar mean and the variance order.
The peak in Proposition~\ref{prop:peak} uses an integer coefficient
comparison. The exact variance and its leading constant use finite-field
elimination in Section~\ref{sec:haar}. The example above uses a separate
count of $6^5$ words. Exact programs also check the two-site gain
and the phase-point witnesses.

The \href{https://github.com/macklpgr/quantum-concentration/tree/v3/five-copy}{proof files and programs}
include the Lean sources, the integer certificate and instructions
for reproducing the calculations.

\end{document}